\documentclass[11pt,a4paper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathcal E}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Rea}{\operatorname{Re}}

\newcommand{\dd}{\mathrm d}

\newcommand{\calS}{\mathsf S}
\title{The total energy cost of hiding a compact spatial direction\\
from a finite-time Klein--Gordon laboratory}

  \author{Lin Tao\\\small Independent Researcher, Shanghai, China\\
  \small \textnormal{Correspondence: }\texttt{teller.lin@outlook.com}\\
  \small ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}}
  \hypersetup{pdfauthor={Lin Tao}}

\hypersetup{pdftitle={The total energy cost of hiding a compact spatial direction from a finite-time Klein--Gordon laboratory}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
How much excitation energy can conceal a periodic spatial direction from a local laboratory? We compare a massive real Klein--Gordon field in Minkowski spacetime with its periodic counterpart of circumference $L$. A ball of radius $\ell$ is observed for time $T$, leaving positive slack $\delta=L-2\ell-T$ before the first winding signal. Each incident state is independently chosen, globally normal and Hadamard. At fixed mass, circumference and radius, the least possible maximum of the two vacuum-subtracted mean energies for identical laboratory Weyl restrictions grows as $\Theta(L/\delta^2)$ as $\delta$ tends to zero. We construct matching coherent mixtures and prove a converse for arbitrary admissible states by summing over transverse modes. At a sufficiently small coefficient of this energy scale, a finite randomized menu of calibrated Weyl cosine effects gives a uniform probability gap with logarithmic independent-copy complexity in the inverse error tolerance. The menu varies with the slack. Under any fixed spacetime $H^4$ control bound, one pair of states suppresses all such contrasts uniformly. Preparation may extend beyond the laboratory.
\end{abstract}

\section{Question, model and results}
Local covariance does not by itself determine whether two globally different backgrounds admit the same local state at a specified finite \emph{total} energy. Vacuum image correlations and detector responses can reveal a quotient topology when the state is specified \cite{langlois,bhattacharya}; the unknown-state problem is different. Here the geometry, mass and clock are known up to a binary choice of background, and the incident states on the two backgrounds may be chosen independently. The question is how much actual excitation energy is necessary and sufficient to hide the choice before a causal signal can complete its first winding.

Set $c=\hbar=1$, and let
\[
 M_F=\R\times\R^3,\qquad M_C=\R\times(S^1_L\times\R^2),\qquad
 P=\partial_t^2-\Delta+m^2,\quad m>0.
\]
The periodic scalar is untwisted, with period $L$ in the first spatial coordinate. Fix $0<\ell<L/2$, and identify the ball $B_\ell$ in the common centered chart of the two spatial manifolds. Write
\begin{equation}\label{geom}
 D=L-2\ell,\quad U_T=(0,T)\times B_\ell,\quad
 \delta=D-T,\quad t_c=T/2,\quad a=\ell+T/2=(L-\delta)/2.
\end{equation}
Throughout the main results $0<T<D$. Let $\omega_X=\sqrt{-\Delta_X+m^2}$ and $H_X=d\Gamma(\omega_X)$ in the respective vacuum Fock representations ($X=F,C$). The energy zero is the respective vacuum, not a common Casimir subtraction. An admissible state is a globally normal density operator $\rho_X$ with Hadamard two-point function and finite $E_X=\Tr\rho_X H_X$. There is no hard spectral cutoff, higher energy moment, zero-mean assumption, or Gaussian restriction. The energy is the expectation of the full Hamiltonian on the whole spatial manifold, conserved in the free incoming evolution.

For real $f\in C_c^\infty(U_T)$ define $W_X(f)=\exp(i\Phi_X(f))$. The commutators agree: any nonzero image of a pair of spatial points in $B_\ell$ has separation at least $D$, whereas their time separation is less than $T$. Thus equality of the characteristic functionals implies equality on the common Weyl algebra (products reduce by the common Weyl relations). Define
\begin{equation}\label{opt}
 \E(T)=\inf\left\{\max(E_F,E_C):
 \begin{gathered}\rho_F,\rho_C\text{ admissible},\\
 \Tr\rho_FW_F(f)=\Tr\rho_CW_C(f)\quad\forall f\in C_c^\infty(U_T;\R)
 \end{gathered}\right\}.
\end{equation}
The two states may depend on $T$, but neither may depend on the setting $f$.

\begin{theorem}[Exact matching]\label{th:energy}
For fixed $L,m,\ell$, there are constants $A>0$, $B<\infty$, and $\delta_0>0$ such that
\begin{equation}\label{sharp}
 A\frac{L}{\delta^2}\le \E(D-\delta)\le B\frac{L}{\delta^2},
 \qquad 0<\delta\le\delta_0.
\end{equation}
In particular, exact equality is attainable with finite energy at each positive slack, but no matching family has a uniformly finite energy cap as the slack vanishes. The upper bound holds for every $0<T<D$.
\end{theorem}

The bounded binary observation used below is the calibrated effect
\begin{equation}\label{effect}
 Q_X(f)=\frac{I+\Rea W_X(f)}2,
 \qquad \calS(f)^2=\sum_{|\gamma|\le4}L^{2+2|\gamma|}
 \int_{\R^4}|\partial^\gamma f|^2\,\dd t\,\dd^3x.
\end{equation}
Here $\Rea W=(W+W^*)/2$, and the real test is extended smoothly by zero from its compact support. This is the ideal cosine Ramsey Weyl measurement. A time-ordered linear controlled source produces a c-number commutator phase; the phase is common in the pre-winding tube and can be compensated in this readout model. We assume the effect as calibrated, not a detailed physical meter or bandwidth theorem. The norm is dimensionless for $[f]=\mathrm{length}^{-3}$, includes time derivatives, and controls amplitude and first derivatives by Sobolev embedding at fixed $L$.

\begin{theorem}[Finite statistical separation]\label{th:stat}
There are $g>0$ and $c_{\rm stat}>0$ depending only on the fixed model and a fixed smooth bump. For each $0<\delta\le\delta_0$ and $0\le E\le c_{\rm stat} L/\delta^2$, there is a finite common menu $f_1,\ldots,f_N\in C_c^\infty(U_T;\R)$ with $N=\Theta(L/\delta)$ and finite, state-independent $\max_i\calS(f_i)=Q_\delta$. For the probability of a yes bit when the setting is chosen uniformly at random,
\[
 p_X=\frac1N\sum_i\Tr\rho_X Q_X(f_i),
 \qquad \inf_{\rho_C:E_C\le E}p_C-\sup_{\rho_F:E_F\le E}p_F\ge g/2.
\]
The decision rule uses the known state-independent midpoint in Section~\ref{sec:decision}. With independent copies of the same fixed incident state in each world, $n\ge (8/g^2)\log(1/\alpha)$ repetitions suffice for each of the two worst-case decision errors to be at most $\alpha$. If each actual binary probability incurs an additional absolute error at most $g/8$, $n\ge (32/g^2)\log(1/\alpha)$ suffices with independent trials. The bound on the number of copies is independent of $\delta$; no such bound on the menu's control norm is asserted.
\end{theorem}

\begin{theorem}[Fixed-control countercalibration]\label{th:fixed}
For any $c>0$ there is, at every sufficiently small $\delta$, a pair of admissible states with $E_X\le c L/\delta^2$, chosen independently of all settings, such that for every $Q<\infty$,
\begin{equation}\label{fixbound0}
 \sup_{\substack{f\in C_c^\infty(U_T;\R)\\\calS(f)\le Q}}
 |\Tr\rho_F Q_F(f)-\Tr\rho_C Q_C(f)|
 \le C\big(Qd^{7/2}+Qd^{9/2}\big),\quad d=\delta/L,
\end{equation}
where $C$ depends on $L,m,\ell,c$, not on $Q,\delta$ or the test. Hence a constant probability gap against the whole state class at the same cap requires a diverging control norm; the bound implies $Q_\delta=\Omega(d^{-7/2})$ for a constant gap obtained from a mixture of single settings. This is not a sharp control-rate claim.
\end{theorem}

\section{Common diamond and exact Cauchy restrictions}\label{sec:envelope}
The open diamond $\mathcal D_a=\{(t,x):|t-t_c|+|x|<a\}$ contains $U_T$ and embeds in both geometries. For two events in the diamond, their time separation is less than $2a-|x|-|y|<L-|x|-|y|$, so no winding causal curve can connect them. The nonwinding causal relations are the ordinary Minkowski ones. The diamond is causally convex in both spacetimes, and the pullback of a compact test in $U_T$ to middle-slice Cauchy smearings is identical and supported strictly within $B_a$ by finite propagation.

In the converse direction exact agreement on the tube implies agreement of the symmetric uncentered two-point functions on $U_T\times U_T$. Indeed equality holds for every real multiple and every sum of tests; differentiating the individual characteristic functions at zero (finite second moments) and polarizing proves the statement. This is an exact implication, not a stable moment-reconstruction procedure. Hadamard differences from the respective vacua are smooth; the two vacuum restrictions differ by smooth nonzero image contributions on $\mathcal D_a\times\mathcal D_a$. Their resulting symmetric two-point difference is therefore a smooth bisolution there.

We use Strohmaier's scalar distributional unique-continuation theorem \cite[Definition 3.1 and Theorem 3.2]{strohmaier}: for the wave operators with the stated local time-analytic coefficient property, vanishing on an open set extends to its timelike envelope. Our constant-coefficient massive KG operator satisfies the hypothesis on the common diamond. For any $|x|<a$ choose $x_0\in B_\ell$ with $|x-x_0|<T/2$. There is an $\epsilon>0$ such that the inequality remains strict with $T/2-\epsilon$. The vertical segment from $(\epsilon,x_0)$ to $(T-\epsilon,x_0)$ can be deformed to a timelike round trip through $(t_c,x)$ by convex interpolation of spatial paths parametrized by $t$; both strict speed and diamond margins permit smoothing. The envelope thus contains a neighborhood of the middle slice over $B_a$. Applying the theorem successively in each argument of the bisolution shows equality of the Cauchy covariance blocks (including the uncentered momentum block) on $B_a\times B_a$. No equality of weak closures of two different representations, nor analyticity of the incoming states, is required. The same scalar theorem will be used for a real Hilbert-space density statement in Section~\ref{sec:density}.

\section{Positive global matching construction}\label{sec:upper}
At $t_c$ use the Cauchy data $q=\phi$, $p=\partial_t\phi$. Write $d_q,d_p$ for cylinder minus flat symmetrized vacuum covariance kernels in the two diagonal blocks. On the common ball, the quotient image representation \cite{langlois} gives
\begin{align}\label{image}
 d_q(x,y)&=\sum_{n\ne0}K(r_n^2),&
 d_p(x,y)&=2\sum_{n\ne0}K'(r_n^2),\\
 r_n&=|x-y+nLe_1|,&
 K(s)&=\frac{mK_1(m\sqrt s)}{4\pi^2\sqrt s}
 =\frac1{16\pi^2}\int_0^\infty u^{-2}e^{-m^2u-s/(4u)}\,\dd u.\notag
\end{align}
The multiplier $1/(2\omega_X)$ has heat weight $e^{-m^2u}/(2\sqrt{\pi u})$. Periodizing the Euclidean heat kernel in the first coordinate gives the cylinder kernel by its Fourier series. Removing the direct term leaves precisely the integral above, with exponential suppression at $u=0$ on compact subsets of the common ball. The prime denotes the derivative in $s$; the momentum sign follows from $\partial_t\partial_{t'}K(r^2-(t-t')^2)$ at equal time. The symmetric mixed block is zero. The positive mass ensures convergence with all derivatives away from image diagonals.

\subsection{Exact positive decomposition}
Set $b=L/2-\delta/4$ and $\chi(x)=S((b-|x|)/(b-a))$, with $S(u)=0$ for $u\le0$, $S(u)=1$ for $u\ge1$, and
\[
 S(u)=\frac{e^{-1/u}}{e^{-1/u}+e^{-1/(1-u)}}\quad(0<u<1).
\]
This smooth cutoff equals one on $B_a$, is supported in $\overline B_b$, and has $|\nabla\chi|\le4M_S/\delta$, where $M_S=\|S'\|_\infty$. It extends by zero in both spatial manifolds. With $\xi\in\R$, $k\in\R^2$, put
\[
\begin{gathered}
 \lambda=\sqrt{m^2+\xi^2+|k|^2},\qquad
 \dd\nu=\frac{\dd\xi\,\dd^2k}{2(2\pi)^3\lambda(1-e^{-L\lambda})},\\
 u_{\pm,j}(x)=\chi(x)e^{-\lambda(L/2\mp x_1)}\varphi_j(k\cdot x_\perp),
\end{gathered}
\]
where $\varphi_1=\cos$ and $\varphi_2=\sin$. To derive the decomposition, represent the flat equal-time multiplier $1/(2\omega_F)$ as the $\xi$ integral of $(\xi^2+|\mathbf k|^2+m^2)^{-1}$ with measure $\dd\xi/(2\pi)$. The longitudinal Fourier integral is $e^{-\lambda|x_1-y_1|}/(2\lambda)$. The nonzero winding sum for $|x_1-y_1|<L$ is
\[
 \sum_{n\ne0}e^{-\lambda|x_1-y_1+nL|}
 =\frac{e^{-L\lambda}}{1-e^{-L\lambda}}
 \big(e^{\lambda(x_1-y_1)}+e^{-\lambda(x_1-y_1)}\big).
\]
The transverse cosine decomposes into the two real products $\varphi_j(k\cdot x_\perp)\varphi_j(k\cdot y_\perp)$. Hence, with $u\otimes v$ denoting the real rank-one kernel,
\begin{align}\label{factor}
 \chi d_q\chi&=\int\sum_j (u_{+,j}\otimes u_{-,j}+u_{-,j}\otimes u_{+,j})\,\dd\nu,\\
 \chi d_p\chi&=-\int\xi^2\sum_j (u_{+,j}\otimes u_{-,j}+u_{-,j}\otimes u_{+,j})\,\dd\nu.\notag
\end{align}
The second equation follows by applying $-\Delta_x+m^2$ to the \emph{uncut} image kernel, multiplying by $-\lambda^2+|k|^2+m^2=-\xi^2$, and only then cutting off. The auxiliary continuous integration does not replace the physical cylinder spectrum.

Define four positive real covariances ($u^{\otimes2}=u\otimes u$):
\begin{align}\label{positive}
 S_q^\pm&=\tfrac12\int\sum_j(u_{+,j}\pm u_{-,j})^{\otimes2}\,\dd\nu,\\
 S_p^\pm&=\tfrac12\int\xi^2\sum_j(u_{+,j}\mp u_{-,j})^{\otimes2}\,\dd\nu.\notag
\end{align}
Thus $S_q^+-S_q^-=\chi d_q\chi$ and $S_p^+-S_p^-=\chi d_p\chi$. The reversed momentum signs are important. At fixed positive slack, the Sobolev norms of all orders of the columns in these integrals are bounded by polynomials in $\lambda$ times $e^{-\lambda\delta/4}$. The associated real integral operators from $L^2(\dd\nu;\R^2)$ to each spatial $H^s$ are Hilbert--Schmidt. Expanding in a real orthonormal basis and using independent standard Gaussian coefficients yields convergent Gaussian data in each $H^s$, in mean square and almost surely. Countable intersection gives smooth compactly supported samples; the covariance kernels are smooth with all Sobolev weights finite.

Take independent classical $q,p$ data with covariances $S_q^+,S_p^+$ in $F$ and $S_q^-,S_p^-$ in $C$. For each datum use the coherent vector with displacement
\[
 z_X=\big(\omega_X^{1/2}q+i\omega_X^{-1/2}p\big)/\sqrt2.
\]
The probability mixture of its rank-one density operators is a positive trace-one trace-norm integral in the actual Fock space. Its energy is exactly
\begin{equation}\label{classenergy}
 E_X=\tfrac12\mathbb E\big(\|\nabla q\|_2^2+m^2\|q\|_2^2+\|p\|_2^2\big),
\end{equation}
by the coherent energy formula and monotone spectral truncation of $H_X$ in the mixture. These norms are whole-space norms. All-order covariance bounds and KG propagation give a smooth added spacetime bisolution, so the states are Hadamard. The centered Gaussian characteristic functional is the product of the vacuum and classical Gaussian characteristic functionals. On $B_a$ both full Cauchy covariance blocks agree by \eqref{positive}; the symmetric mixed block and CCR already agree. The common Cauchy pullback established in Section~\ref{sec:envelope} then proves equality for all Weyl tests and products in the tube. This is full exact matching, not a finite covariance fit. Each sampled compact datum could be sourced before the experiment by $P(\vartheta u)$ for its freely propagated solution $u$ and a smooth time switch $\vartheta$ from zero to one; finite propagation makes that source compact. The preparation is not required to be supported in $B_\ell$ or in a single common chart.

\subsection{The energy estimate}
For real $u$ let $w_q(u)=\|\nabla u\|_2^2+m^2\|u\|_2^2$ and $w_p(u)=\|u\|_2^2$. The parallelogram identity in \eqref{positive} and \eqref{classenergy} gives the nonnegative sum
\begin{equation}\label{energyintegral}
 E_F+E_C=\tfrac12\int\sum_{\sigma=\pm,j}
 [w_q(u_{\sigma,j})+\xi^2 w_p(u_{\sigma,j})] \,\dd\nu.
\end{equation}
Set $e_+=e^{-\lambda(L/2-x_1)}$, $I_b=\int_{B_b}e_+^2$, and $I_{ab}=\int_{B_b\setminus B_a}e_+^2$. At $x_1=b-s$ the transverse area is at most $2\pi bs$; the shell cross-sectional area is at most $\pi(b^2-a^2)\le\pi b\delta/2$. Extending the positive longitudinal integrals to infinity gives
\[
 I_b\le\frac{\pi b}{2\lambda^2}e^{-\lambda\delta/2},\qquad
 I_{ab}\le\frac{\pi b\delta}{4\lambda}e^{-\lambda\delta/2}.
\]
The same bounds hold for the minus tip. In particular the cutoff gradient is integrated only over its actual shell. By $\cos^2+\sin^2=1$ and the bound on $\nabla\chi$,
\begin{align*}
 \sum_j[w_q(u_{+,j})+\xi^2w_p(u_{+,j})]
 &\le 32M_S^2\delta^{-2} I_{ab}+5\lambda^2 I_b\\
 &\le\pi b e^{-\lambda\delta/2}
 \left(\frac{8M_S^2}{\delta\lambda}+\frac52\right).
\end{align*}
For nonnegative radial $G$ in the auxiliary three frequencies,
\[
 \int G(\lambda)\,\dd\nu
 =\frac1{4\pi^2}\int_m^\infty\frac{\sqrt{\lambda^2-m^2}}{1-e^{-L\lambda}}G(\lambda)\,\dd\lambda
 \le\frac1{4\pi^2(1-e^{-Lm})}\int_m^\infty\lambda G(\lambda)\,\dd\lambda.
\]
Combining with \eqref{energyintegral}, bounding the remaining integrals by their values with lower limit zero, and using $b\le L/2$ yields
\begin{equation}\label{upper}
 E_F+E_C\le\frac{b(16M_S^2+10)}{4\pi(1-e^{-Lm})\delta^2}
 \le B\frac L{\delta^2},\qquad B=\frac{16M_S^2+10}{8\pi(1-e^{-Lm})}.
\end{equation}
This estimate retains the energy of the collar gradients and all windings. No cancellation of positive energies or replacement by energy density is used.

\section{A simultaneous lower bound for arbitrary states}\label{sec:lower}
Fix $\delta_0=\min\{D/2,L/256,1/(6m)\}$ and $0<\delta\le\delta_0$. Choose a real nonnegative $\psi\in C_c^\infty(B_{1/4}\subset\R^3)$ with $\|\psi\|_2=1$, for instance a normalized $e^{-1/(1-64|v|^2)}$ on $|v|<1/8$ and zero outside. Write $\beta=\int\psi>0$ and $J=\|\nabla\psi\|_2^2$. Let
\begin{align}\label{lattice}
 R_\perp&=\sqrt{a\delta}/8,\quad z_i\in\delta\mathbb Z^2\cap[-R_\perp,R_\perp]^2,\\
 N&=(2\lfloor R_\perp/\delta\rfloor+1)^2\ge a/(64\delta)\ge L/(256\delta),\notag\\
 c_i^\pm&=(\pm(a-2\delta),z_i),\quad
 h_i^\pm(x)=\delta^{-3/2}\psi((x-c_i^\pm)/\delta),\quad
 h_i=(h_i^++h_i^-)/\sqrt2.\notag
\end{align}
All $2N$ supports are disjoint and strictly in $B_a$: $|x_1|\le a-7\delta/4$, $|x_\perp|\le\sqrt2 R_\perp+\delta/4<\sqrt{a\delta}/4$, and $\delta\le a/16$. In particular the $h_i$ are orthonormal in both spatial Hilbert spaces, with $\|\nabla h_i\|^2=J/\delta^2$. The two transverse dimensions are essential: the cap area is of order $L\delta$, and the number of disjoint cells of area $\delta^2$ is of order $L/\delta$.

For $x,y$ in the opposite supports at one index, the nearest winding image has distance at most $6\delta$. For $m^2s/2\le1$, restricting the integral to $u\in[s/4,s/2]$ in \eqref{image} gives
\[
 -2K'(s)=\frac1{32\pi^2}\int_0^\infty u^{-3}e^{-m^2u-s/(4u)}\,\dd u
 \ge\frac{e^{-2}}{16\pi^2s^2}.
\]
The nearest image satisfies the mass condition; all other terms in $d_p$ have the same pointwise negative sign. Since $\int h_i^\pm=\beta\delta^{3/2}$, the two equal cross terms in $h_i$ give
\begin{equation}\label{contrast}
\begin{aligned}
 V_{Fi}-V_{Ci}&=-\langle h_i,d_p h_i\rangle\ge b_0/\delta,
 & b_0&=\frac{e^{-2}\beta^2}{16\pi^2 6^4},\\
 V_{Xi}&=\tfrac12\langle h_i,\omega_X h_i\rangle\le C_0/\delta,
 & C_0&=\tfrac12\sqrt{J+m^2\delta_0^2}.
\end{aligned}
\end{equation}
The last bound uses $\|h_i\|=1$ and the actual local quadratic form of $\omega_X^2$. This is an integrated massive covariance estimate, not an evaluation at a point.

To exclude quantum corrections of either sign, set $v_{Xi}=i\omega_X^{1/2}h_i/\sqrt2$. Then $p_X(h_i)=a(v_{Xi})+a^\dagger(v_{Xi})$ and $V_{Xi}=\|v_{Xi}\|^2$. The annihilator is antilinear in its one-particle argument. Since $\omega_X^{-1/2}v_{Xi}=ih_i/\sqrt2$, the weighted rank-one sum equals half an orthogonal projection. Conjugation by $\omega_X^{1/2}$ gives the one-particle form inequality
\[
 \sum_i |v_{Xi}\rangle\langle v_{Xi}|\le\tfrac12\omega_X.
\]
Second quantization on finite-particle sectors and passage to the closed energy form imply, simultaneously,
\begin{equation}\label{sumenergy}
 n_X=\sum_i n_{Xi}\le E_X/2,\qquad
 n_{Xi}=\Tr\rho_X a^\dagger(v_{Xi})a(v_{Xi}).
\end{equation}
This uses the energy only once, even though the $v_{Xi}$ themselves need not be orthogonal. On a finite-energy vector both annihilation and creation norms are finite, with squared norms differing by $V_{Xi}$. Expanding the norm of their sum and using Cauchy--Schwarz (also over the density-matrix ensemble) gives the raw second moments
\[
 M_{Xi}=\Tr\rho_X p_X(h_i)^2=V_{Xi}+2n_{Xi}+2\Rea c_{Xi},
 \qquad |c_{Xi}|\le\sqrt{n_{Xi}(n_{Xi}+V_{Xi})}.
\]
Here the anomalous expectation is a quadratic form, requiring no second moment of $H_X$. Cauchy--Schwarz across the indices gives
\[
 \left|\sum_i(M_{Xi}-V_{Xi})\right|
 \le 2n_X+2\sqrt{n_X(n_X+\sum_i V_{Xi})}.
\]
Exact tube matching implies $M_{Fi}=M_{Ci}$ by Section~\ref{sec:envelope}. Inserting \eqref{contrast} and \eqref{sumenergy}, with $Y=N/\delta$ and $E=\max(E_F,E_C)$, yields
\[
 b_0Y\le 2E+2\sqrt{E(E+2C_0Y)}.
\]
For $e=E/Y$, either $2e\ge b_0$, or squaring $b_0-2e\le2\sqrt{e(e+2C_0)}$ gives $e\ge b_0^2/[4(b_0+2C_0)]$; this latter inequality holds in both cases. Hence
\begin{equation}\label{lower}
 E\ge\frac{b_0^2}{4(b_0+2C_0)}\frac N\delta
 \ge A\frac L{\delta^2},\qquad A=\frac{b_0^2}{1024(b_0+2C_0)}>0.
\end{equation}
The converse includes arbitrary means and anomalous correlations, not only positive classical corrections. Equations \eqref{upper} and \eqref{lower} prove Theorem~\ref{th:energy}. The spatial directions above are mathematical tests of an exact necessary condition, not claimed laboratory measurements.

For comparison, a single fixed Hadamard pair cannot agree on the entire maximal open tube $U_D$ even without an energy cap. Take interior events $(\epsilon, (\ell-\epsilon)e_1)$ and $(D-\epsilon,-(\ell-\epsilon)e_1)$ approaching its opposite temporal and spatial boundaries. The nearest winding squared spacelike interval is $8D\epsilon$ and its vacuum contribution diverges as $1/(32\pi^2 D\epsilon)+O(|\log\epsilon|)$. The direct term cancels as a distribution; all other winding terms remain bounded. Each state's difference from its own vacuum is smooth near the limiting pair, so cannot cancel the divergence. Equality of all Weyl expectations would imply equality of the symmetric two-point distributions and hence of their smooth interior difference, a contradiction. This qualitative obstruction alone would not prove \eqref{lower} for changing states.

\section{A bounded statistical witness from the same energy budget}\label{sec:stat}
Exact equality of the full algebra permits the preceding second-moment argument, but finite-accuracy probabilities do not in general control a Hessian at the origin of an unknown characteristic functional. Instead we use a uniform bounded-effect estimate and a common real approximation of the exterior mathematical targets by laboratory smearings.

\subsection{An energy-form estimate for a Weyl effect}
For a one-particle vector $v$ with $\omega^{-1/2}v$ square integrable, write $A_v=a(v)$, $V=\|v\|^2$ and $n_v=\Tr\rho A_v^* A_v$. The one-particle form inequality $|v\rangle\langle v|\le\|\omega^{-1/2}v\|^2\omega$ gives $n_v\le E\|\omega^{-1/2}v\|^2$. Define $W(v)=e^{i(A_v+A_v^*)}$ and $\chi(s)=\Tr\rho W(sv)$. Then
\begin{equation}\label{bounded}
 |\chi(1)-e^{-V/2}|\le 2\sqrt{n_v},\qquad
 \left|\Tr\rho\frac{I+\Rea W(v)}2-\frac{1+e^{-V/2}}2\right|\le\sqrt{n_v}.
\end{equation}
Indeed, finite energy implies finite norms of both $A_v$ and $A_v^*$ acting on every vector of finite energy form norm. The spectral theorem permits differentiation of $\chi(s)$ on those vectors. The Weyl commutation identity $A_vW(sv)=W(sv)A_v+isV W(sv)$, first on exponential vectors and then on the annihilator domain, gives
\[
 \chi'(s)+sV\chi(s)=i\Tr\rho\{A_v^*W(sv)+W(sv)A_v\}.
\]
The right side is a form expression with the creation operator on the bra, bounded in modulus by $2\sqrt{n_v}$. The density-matrix spectral ensemble justifies the trace and differentiation by the summable first-moment bound $2\sqrt{n_v}+\sqrt V$. Integrating with the factor $e^{s^2 V/2}$ from zero to one proves \eqref{bounded}. This estimate is valid at the actual chosen Weyl amplitude, with arbitrary energy tails; it requires no second energy moment or uniform Taylor remainder.

\subsection{Dimensionless mathematical targets}
Use exactly the $h_i$ of \eqref{lattice}, now with amplitude $\sqrt\delta$, and put
\[
 w_{Xi}=i\sqrt{\delta/2}\,\omega_X^{1/2}h_i,\qquad
 A_{Xi}=\|w_{Xi}\|^2=\delta V_{Xi},\qquad
 q^0_{Xi}=\tfrac12(1+e^{-A_{Xi}/2}).
\]
By \eqref{contrast}, $A_{Xi}\le C_0$, $A_{Fi}-A_{Ci}\ge b_0$, and thus
\begin{equation}\label{g}
 q^0_{Ci}-q^0_{Fi}\ge g,\qquad g=\tfrac14 b_0e^{-C_0/2}>0.
\end{equation}
The bound is the integral of the derivative of $(1+e^{-A/2})/2$ between the two variances. These numbers are known model calibrations, not assumed measured values of the unknown state. The scaled weighted projection identity is
\[
 \sum_i |\omega_X^{-1/2}w_{Xi}\rangle\langle\omega_X^{-1/2}w_{Xi}|=\tfrac\delta2\Pi_X,
\]
where $\Pi_X$ is the orthogonal projection onto the span of the $h_i$.

\subsection{Simultaneous real approximation by compact laboratory tests}\label{sec:density}
In the spatial $L^2$ realization use
\begin{equation}\label{Kmap}
 K_X f=(2\omega_X)^{-1/2}\int e^{i\omega_X(t-t_c)}f(t,\cdot)\,\dd t,
 \qquad \|K_X f\|\le (2m)^{-1/2}\int\|f(t,\cdot)\|_2\,\dd t.
\end{equation}
For a real test $\Phi_X(f)=a(K_X f)+a^\dagger(K_X f)$. Let $\mathcal V$ be the closure of the image of $C_c^\infty(U_T;\R)$ under $K_F\oplus K_C$ in the \emph{real} Hilbert space underlying $\mathcal H_F\oplus\mathcal H_C$. We claim that $(w_{Fi},w_{Ci})\in\mathcal V$ for every $i$. Separate world-dependent approximants, or complex test functions, would not suffice.

For any $(z_F,z_C)$ in the real orthogonal complement, the functional on real diamond tests
\[
 u(f)=\Rea(\langle z_F,K_F f\rangle+\langle z_C,K_C f\rangle)
\]
is a real distribution by \eqref{Kmap}, solves the common KG equation since $K_X(Pf)=0$, and vanishes in $U_T$. The scalar unique-continuation theorem used in Section~\ref{sec:envelope} implies that $u$ vanishes in a neighborhood of the middle slice over $B_a$. Choose smooth nonnegative real time mollifiers $r_\eta$ of integral one supported in $(-\eta,\eta)$. For sufficiently small $\eta$, the comparison tests $-\sqrt\delta\,r_\eta'(t-t_c)h_i(x)$ are supported in the vanishing neighborhood. By integration by parts their $K_X$ images are
\[
 i\sqrt{\delta/2}\,\omega_X^{1/2}
 \left(\int e^{i\omega_X s}r_\eta(s)\,\dd s\right)h_i
 \longrightarrow w_{Xi}.
\]
The multiplier is bounded by one and converges pointwise to one; the spectral theorem gives convergence in each actual one-particle space. Hence the orthogonal vector annihilates the target pair. The real orthogonal-complement criterion proves the claim. The comparison tests in this proof are not allowed readout settings; actual settings are selected entirely within $U_T$. This is an application of the known real density method \cite[Theorem 5.1]{strohmaier}, in a two-world direct sum, not quantitative inverse continuation or operator-norm approximation of Weyl unitaries.

Choose the common tolerance
\begin{equation}\label{tol}
 \eta_0=\min\{1,g/[2(2\sqrt{C_0}+1)]\},\quad
 \epsilon_\delta=\min\{\eta_0,\sqrt{m\delta/(2N)}\}.
\end{equation}
The claim supplies a common real test $f_i\in C_c^\infty(U_T)$ for every index with
\begin{equation}\label{res}
 \|K_F f_i-w_{Fi}\|^2+\|K_C f_i-w_{Ci}\|^2<\epsilon_\delta^2.
\end{equation}
All these tests can be chosen and certified before sampling; see Section~\ref{sec:certificate}. They can be used in either world, without knowing the actual incoming state. Set $v_{Xi}=K_X f_i$. The synthesis map from $\C^N$ to $\mathcal H_X$ with columns $\omega_X^{-1/2}v_{Xi}$ has norm bounded by the target norm plus the Hilbert--Schmidt error:
\[
 \|S_X\|\le\sqrt{\delta/2}+\sqrt{N\epsilon_\delta^2/m}\le\sqrt{2\delta}.
\]
This is where the mass gap turns the direct-sum approximation into simultaneous energy control. Conjugating the resulting inequality $S_XS_X^*\le2\delta I$ by $\omega_X^{1/2}$ and second quantizing gives
\begin{equation}\label{robustbudget}
 \sum_i |v_{Xi}\rangle\langle v_{Xi}|\le2\delta\omega_X,
 \qquad \sum_i n_{Xi}\le2\delta E_X,
 \quad n_{Xi}=\Tr\rho_X a^\dagger(v_{Xi})a(v_{Xi}).
\end{equation}
This estimate does not add $N$ copies of the incoming energy cap. At fixed $L,m,\ell$, the tolerance in \eqref{tol} is of order $\delta$ for sufficiently small slack; the required control norm to attain it is not estimated from above.

\subsection{Probability gap and decision rule}\label{sec:decision}
The target and actual vacuum variances differ by at most $(2\sqrt{C_0}+\epsilon_\delta)\epsilon_\delta$, so their cosine probabilities differ by at most $g/8$ by \eqref{tol}. With $\bar q_X^0=N^{-1}\sum_i q_{Xi}^0$, the bound \eqref{bounded}, Cauchy--Schwarz over settings, and \eqref{robustbudget} yield
\begin{equation}\label{pgap}
 |p_X-\bar q_X^0|\le g/8+\frac1N\sum_i\sqrt{n_{Xi}}
 \le g/8+\sqrt{2\delta E_X/N}.
\end{equation}
Define $c_{\rm stat}=g^2/32768$. Since $N\ge L/(256\delta)$, $E_X\le c_{\rm stat}L/\delta^2$ implies $E_X\le g^2N/(128\delta)$, making the right side of \eqref{pgap} at most $g/4$. The target gap is at least $g$ by \eqref{g}, so the composite probability sets are separated by at least $g/2$ uniformly over independent choices of the two states.

Select the setting uniformly and independently each time. With independent preparations of the same fixed density operator across all settings, the marginal bits are Bernoulli with mean $p_X$. Compare their empirical mean with the known midpoint $\theta=(\bar q_C^0+\bar q_F^0)/2$, choosing $C$ above the threshold and $F$ below (any fixed tie rule). The ideal margin is $g/4$; a probability error bounded by $g/8$ leaves at least $g/8$. Independent trials with possibly different bounded instrumental errors are covered by the same one-sided Hoeffding inequality. The two error bounds are respectively $e^{-ng^2/8}$ and $e^{-ng^2/32}$. Numerical threshold error can be allocated part of the margin, for example $g/16$ each for threshold and probability errors. No setting is selected using the state, no data are rejected, and no estimate of each of the $N$ individual means is required. This proves Theorem~\ref{th:stat}.

For the dependence on error tolerance, the two vacua are admissible at every cap. Under a real cosine Weyl effect their yes probabilities are at least $1/2$. Conditional on common setting randomness, the all-yes transcript of $n$ independent copies has probability at least $2^{-n}$ in both worlds. Even with a randomized decision, the sum of the two errors contributed by this transcript is at least $2^{-n}$. The argument also holds for adaptive cosine-only setting choices by following the all-yes path under the common random seed. Hence $n\ge\log_2(1/(2\alpha))$ if both errors must be at most $\alpha$. Together with the upper bound this gives logarithmic copy complexity in $1/\alpha$ for the stipulated cosine-only class, not a converse for arbitrary quantum measurements.

\section{Finite certification of the laboratory menu}\label{sec:certificate}
The positive result requires a finite achievable norm at each slack, not a uniform norm bound. We specify a terminating selection procedure for computable numerical inputs $L,m,\ell,\delta$; no particular numerical geometry or waveform is presumed.

Enumerate finite rational real linear combinations of translates and positive dilates of the four-dimensional smooth bump $e^{-1/(1-|y|^2)}$ on $|y|<1$, zero outside, with rational centers and radii in coordinates scaled by $L$ and source scale $L^{-3}$. Retain only atoms with certified closed support strictly in $U_T$. This dictionary is dense among compact smooth real tests for the norm $\int\|f(t)\|_2\dd t$: convolve a test by a sufficiently small bump within its support collar, approximate the convolution by finite translated-bump Riemann sums, and approximate coefficients rationally. Equation \eqref{Kmap} gives density for the joint one-particle topology. For each target, dovetail candidate descriptions and numerical precisions until a strict certified residual less than $\epsilon_\delta^2/2$ is found. The real density result guarantees termination, because a strictly better approximation exists. One can supply the lattice index in \eqref{lattice} as finite input to avoid deciding boundary equalities of computable reals. Alternatively set $r_*=R_\perp/\delta>1$ and dovetail strict comparisons for integers $k\ge1$ until $k<r_*<2k+1$ is certified. Such an integer exists since the open intervals $(k,2k+1)$ cover $(1,\infty)$. Keeping indices of absolute value at most $k$ in each coordinate gives $N=(2k+1)^2>a/(64\delta)$ with the same support and energy bounds. For this algorithm take the explicit normalized bump of Section~\ref{sec:lower}. Freeze the chosen actual tests, residual certificates, and a finite upper bound on their norms \eqref{effect} before the first shot. Termination is not asserted if a tighter apparatus norm is imposed on the dictionary.

For specificity use the spatial Fourier transform $\widehat h(k)=\int e^{-ik\cdot x}h(x)\dd^3x$ and $\widehat f_c(\omega,k)=\int e^{i\omega(t-t_c)-ik\cdot x}f(t,x)\dd t\dd^3x$. Both transforms are ordinary common-chart integrals evaluated at the appropriate frequencies. With $\omega=\sqrt{|k|^2+m^2}$, the exact spectral measures and residual are
\begin{align*}
 \dd\mu_F&=\frac{\dd^3 k}{(2\pi)^3},&
 \dd\mu_C&=\frac1L\sum_{k_1=2\pi n/L}\frac{\dd^2k_\perp}{(2\pi)^2},\\
 \mathcal R_{Xi}(f)&=\int\frac{|\widehat f_c(\omega,k)-i\sqrt\delta\,\omega\widehat h_i(k)|^2}{2\omega}\,\dd\mu_X(k).
\end{align*}
Thus \eqref{res} is precisely a certificate on the sum of the two residuals, not agreement on sampled spectral points. Target probabilities can be calibrated from $A_{Xi}=\delta\int\omega|\widehat h_i|^2\dd\mu_X/2$.

A direct spectral tail certificate is available. For integer $r\ge2$ put $B_f=\|(1-L^2\Delta_x)^r f\|_{L^1(\dd t\,\dd x)}$ and $B_h=\|(1-L^2\Delta_x)^r h_i\|_{L^1(\dd x)}$. Integration by parts and $\omega\le(m+1/L)\sqrt{1+L^2|k|^2}$ bound the residual integrand by
\[
 M(1+L^2|k|^2)^{-2r+1/2},\qquad M=B_f^2/m+\delta B_h^2(m+1/L).
\]
For $|k|>R$ its integral is bounded by $M(1+L^2R^2)^{-1}$ times
\[
 \int(1+L^2|k|^2)^{-2}\dd\mu_F=\frac1{8\pi L^3},\qquad
 \int(1+L^2|k|^2)^{-2}\dd\mu_C\le\frac{13}{48\pi L^3}.
\]
The cylinder estimate follows by the exact transverse integral $(4\pi L^2)^{-1}(1+4\pi^2 n^2)^{-1}$ and $1+2\sum_{n\ge1}(4\pi^2n^2)^{-1}=13/12$ as a bound on the dimensionless sum. The same tail majorant with $B_f=0$ handles calibration. On compact domains the smooth Fourier integrals and their derivatives admit arbitrarily accurate quadrature enclosures. Strict support and norm certificates follow from the known bump descriptions, with derivative bounds or interval integration. No discrete approximation of the actual cylinder spectrum or uncertified numerical continuation is needed. The search can nevertheless be very expensive; neither its stopping index nor its coefficient size, physical bandwidth, or upper asymptotic control cost is quantified here.

\section{A fixed-\texorpdfstring{$H^4$}{H4} control ceiling cannot give the uniform gap}\label{sec:fixed}
We now construct the pair in Theorem~\ref{th:fixed} using the same positive construction, not an independent fit for each measured setting. Fix any $c>0$, and choose $\Lambda>1$ with $B/\Lambda^2\le c$, where $B$ is from \eqref{upper}. Take $0<\delta< D/(\Lambda+1)$, so that both $T_0=D-\Lambda\delta$ and $T_0-\delta$ are positive. The construction for $U_{T_0}$ yields a pair of globally normal Hadamard states with $E_X\le BL/(\Lambda\delta)^2\le cL/\delta^2$, whose characteristic functionals coincide for every real compact test in $U_{T_0}$. The same pair is used for the longer $U_T$ and for all settings.

Let $f\in C_c^\infty(U_T;\R)$ satisfy $\calS(f)\le Q$. Choose a common smooth temporal cutoff $k(t)$ taking values in $[0,1]$, equal to one for $t\le T_0-\delta$ and zero for $t\ge T_0-\delta/2$. Then $f_0=kf\in C_c^\infty(U_{T_0})$, and $b=f-f_0$ is supported in a final collar of width $\Lambda\delta$. The cutoff is a mathematical comparator, not an additional control setting. Since $f$ and its first three time derivatives vanish at $T$ after smooth zero extension, the integral Taylor formula for the $L^2_x$-valued control and Cauchy--Schwarz give
\[
 \|f(t,\cdot)\|_2\le\frac{(T-t)^{7/2}}{6\sqrt7}\|\partial_t^4 f\|_{L^2(\dd t\dd x)}
 \le\frac{Q(T-t)^{7/2}}{6\sqrt7 L^5}.
\]
This is a statement about the deterministic test, not a moment expansion of the state. Writing $d=\delta/L$, $\mu=mL$, $\tau=D/L$, and $C_\Lambda=\Lambda^{9/2}/(27\sqrt7)$ gives
\begin{equation}\label{collar}
 \mathcal A=\int\|b(t,\cdot)\|_2\dd t\le C_\Lambda Q L^{-1/2}d^{9/2}.
\end{equation}
Set $e_X=K_X b$. By \eqref{Kmap} and the mass gap,
\[
 \|e_X\|\le\mathcal A/\sqrt{2m},\qquad
 \|\omega_X^{-1/2}e_X\|\le\mathcal A/(\sqrt2 m).
\]
Both $f_0$ and $b$ are supported in the common pre-winding tube. The Weyl relation therefore gives
\[
 W_X(f)=\zeta W_X(f_0)W_X(b),
\]
with the same unit-modulus factor $\zeta$ in both worlds because their smeared commutators there agree. In particular the phase is factored out \emph{before} taking the difference; no estimate on its size is needed.

The field estimate obtained from the annihilation bound and the CCR on a finite-particle energy core extends in the energy-form norm: the self-adjoint Segal field is closed, so approximation in that norm includes the form domain of $H_X$ in the domain of the field for this $e_X$. The spectral theorem hence gives $\|(W_X(b)-I)\psi\|\le\|(a(e_X)+a^\dagger(e_X))\psi\|$ on this form domain. Using that $W_X(f_0)$ is unitary, then applying this estimate in the spectral ensemble of $\rho_X$ and Cauchy--Schwarz for the energy means, yields
\[
 |\Tr\rho_X W_X(f_0)(W_X(b)-I)|
 \le 2\sqrt E\|\omega_X^{-1/2}e_X\|+\|e_X\|,\qquad E=c/(Ld^2).
\]
By \eqref{collar} the right side is bounded by
\begin{equation}\label{BQ}
 \mathcal B_Q(d)=C_\Lambda\left[\frac{\sqrt{2c}}\mu Qd^{7/2}
 +\frac{Q}{\sqrt{2\mu}}d^{9/2}\right].
\end{equation}
The $f_0$ expectations coincide exactly. After factoring out $\zeta$, subtract these common expectations. The difference of the complex characteristic functions at $f$ is thus bounded by $2\mathcal B_Q(d)$, and the difference of the cosine probabilities by $\mathcal B_Q(d)$. The latter bound also holds with a common fixed or setting-dependent Ramsey phase. It is uniform over all test shapes and any finite menu size under the same norm budget; there is no need to posit a common interior temporal margin on the tests. Equations \eqref{BQ} and \eqref{fixbound0} prove Theorem~\ref{th:fixed}. In particular, $Q=o(d^{-7/2})$ implies a vanishing contrast, and a fixed nonzero gap forces $Q=\Omega(d^{-7/2})$ by this bound. The proof does not supply a matching upper rate for $Q_\delta$.

At fixed $Q$ a fixed nonzero absolute probability error can therefore hide the two hypotheses for sufficiently small slack, even with arbitrarily many settings in this one-effect class. In the ideal noiseless independent-copy model a vanishing gap does not preclude successful discrimination with a growing number of copies: a coupling or total-variation telescoping bound gives at most $n\mathcal B_Q(d)$ transcript distance for $n$ such trials (including common adaptive setting choices). No approximate equality in the state norm on the full local algebra, or impossibility for arbitrary joint POVMs, follows from this countercalibration.

\section{Relation to established results and scope}
The local covariance and Hadamard framework is established \cite{bfv,verch,radzikowski}. Neither local quasi-equivalence nor qualitative phase-space compactness or nuclearity \cite{bw,bda} supplies the present energy bounds. In particular there is no globally compact resolvent on the noncompact transverse space, and no compactness of the entire globally energy-bounded state class is invoked. The positive covariance factorization is related in method to constructions of separable quasifree Hadamard states \cite{sanders}; separability on one background or bounded energy density is not the two-background equality of local restrictions at finite total energy. The image method itself is known \cite{langlois}. Work on detector probes of hidden topology \cite{bhattacharya} addresses specified covering-induced states in different geometries rather than the present minimax unknown-state resource. The geometric scaling here is a consequence of tangential near contact and the two-dimensional multiplicity of localized directions, not an assumption of general area-law universality.

The timelike envelope is an established unique-continuation tool \cite{strohmaier,swtt,swanalytic}. The scalar distributional result, rather than an arbitrary-state analyticity assertion, is sufficient for our arguments. Quantitative unique continuation and approximate wave control have been developed in \cite{laurent,laurentlectures}; in particular the near-maximal-domain blowup estimates of Filippas and Oksanen \cite{filippas} are relevant to the unresolved control-norm upper bound. Those results concern specified PDE norms and geometries; no ready-made estimate for the simultaneous moving two-world targets with our spacetime $H^4$ budget is assumed here. Their methods may be useful in a quantitative analysis of the cost of the common approximation. The exact matching proof and finite existence certificate avoid claiming such a quantitative control result.

Relativistic local measurement tradeoffs \cite{falcone} and localized detector-field models \cite{perche,fvmeasurement} provide relevant operational context, but do not identify an ideal calibrated Weyl effect with an arbitrary finite apparatus. Our statistical result is for one real smooth compact Weyl cosine setting per independent copy of the same incoming state. The calibrated effect probabilities and their absolute error model are the stated resources. There is no guarantee of a fixed engineering bandwidth, apparatus-energy bound, local-only preparation, specified waveform-generation cost, or robustness to waveform errors specified in a separate physical norm. The coefficients in \eqref{sharp} are not optimal, and $c_{\rm stat}$ is only a sufficient small coefficient, not a sharp threshold or a statement covering every energy cap below the exact-matching threshold. The proof is at fixed positive $m,L,\ell$, for an untwisted scalar with this contact geometry; it does not assert a uniform massless limit or extensions to interacting theories. Correlated copies, setting-dependent preparations and general joint readouts are outside the statistical claim.

The contribution is the sharp exponent for this specified global matching optimization, a bounded finite-menu statistical implication at the same energy scale, and a countercalibration under fixed control regularity. The existing mathematical ingredients and the related literature are not claimed as new. A focused primary-source comparison found no directly identical optimization or statistical statement, but it is not exhaustive priority certification; no priority claim is made. All constants and full state constructions used for the statements are given above. The work is analytic: the finite certification procedure is specified, not an executed numerical waveform search or an experimental demonstration.

\section*{Declarations}
\noindent\textbf{Funding.} No external funding.\par
\noindent\textbf{Conflicts of interest.} The author declares no conflicts of interest.\par
\noindent\textbf{Data availability.} All proofs and constructions are included in the article. No external dataset was used.\par
\noindent\textbf{AI assistance.} The author directed the research through conversations with an AI assistant. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author checked and understood some, but not all, parts of the work.

\end{document}